%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\kiwirunningheads

\kiwititle{Equal products of distinct factors}{Equal products of distinct factors and their extremal density}
\kiwiauthor
\date{January 2, 2027}
\subjclass[2020]{Primary 11B75; Secondary 11N64, 11N37}
\keywords{Multiplicative function, subset product, extremal density, stability}

\begin{document}
\begin{abstract}
We determine the maximum asymptotic proportion of the first $N$ integers that one can retain if equal products of distinct retained factors must have the same number of factors. The answer is $0.8284995\ldots$ and is unchanged if one asks only for equal parity. Every nearly extremal set differs in $o(N)$ places from the set of numbers with exactly one prime factor above $N^{1/(1+\sqrt e)}$, counted with multiplicity.
\end{abstract}
\maketitle

\input{argument}
\input{references}

\end{document}

%% file: argument.tex
\Needspace{10\baselineskip}
\section{Introduction}

Suppose that two ways of writing the same integer as a product of
distinct members of a set always use the same number of factors.
How much of an initial interval can the set occupy? We show that
the construction suggested by Tao is optimal in density. In fact,
even requiring just the parity of the number of factors to be
determined gives the same answer and the same stability theorem.

Write $[N]=\{1,\ldots,N\}$ and $\Pi(S)=\prod_{a\in S}a$, with $\Pi(\varnothing)=1$. For $A\subseteq[N]$ consider two conditions on all $S,T\subseteq A$.

\begin{itemize}
\item \emph{Equal length.} $\Pi(S)=\Pi(T)$ implies $|S|=|T|$.
\item \emph{Equal parity.} $\Pi(S)=\Pi(T)$ implies $|S|\equiv |T|\pmod 2$.
\end{itemize}

Factors cannot repeat \emph{within} a product. Requiring disjoint subsets is equivalent by cancellation. If one requires nonempty subsets, removing $1$ recovers the conventions above at a cost of at most one element.

Let $M(N)$ and $M_2(N)$ be the largest sizes under equal length and equal parity respectively. Define
\[
d=2\log(1+\sqrt e)-1-4\int_1^{\sqrt e}\frac{\log t}{t+1}\,dt,
\qquad \alpha=\frac{1+d}{2}=0.8284995\ldots,
\]
and write $v_p(n)$ for the exponent of $p$ in $n$. The comparison set is
\[
E_N=\left\{n\in[N]:\ \sum_{p>N^{1/(1+\sqrt e)}}v_p(n)=1\right\}.
\]

\begin{theorem}\label{th:main} As $N\to\infty$,
\[
|E_N|\le M(N)\le M_2(N)\le(\alpha+o(1))N,
\qquad |E_N|=(\alpha+o(1))N.
\]

Moreover, for every $\varepsilon>0$ there are $\delta>0$ and $N_0$ such that for all $N\ge N_0$ and every $A\subseteq[N]$ satisfying equal parity,
\[
|A|\ge(\alpha-\delta)N\quad\Longrightarrow\quad
|A\triangle E_N|\le\varepsilon N .
\]
\end{theorem}

Here $\triangle$ denotes symmetric difference. The sharp \emph{asymptotic} deficit for the equal-length condition is thus $1-\alpha=0.17150049\ldots$.

\subsection{The problem and previous bounds}
Erdős asked whether an infinite set with the equal-length property
can have density arbitrarily close to one and whether the finite
maximum can be $(1-o(1))N$ \cite{ref3}. The early formulation
\cite[p.~182, (4)]{ref1} leaves the convention on repetitions open.
The later survey \cite[p.~114]{ref2} specifies subsets, reports
negative answers by Ruzsa, and leaves the optimal finite deficit open.
Li~\cite[pp.~1--2]{ref7} notes that no proof of Ruzsa's statements
for distinct factors had appeared. The problem page~\cite{ref3}
suggests that Erdős may have had the version with repetitions in mind.

Erdős \cite[p.~182, (4)]{ref1} credits Selfridge with a construction
of density approaching $1/e$ using a block of large primes. For a finite
interval, Tao observed that one can use the moving cutoff in $E_N$
\cite{T,ref7}. This set is the negative set of the Hall--Montgomery
sign~\cite[\S2]{Hall}, the completely multiplicative function taking $+1$ at primes
up to $N^{1/(1+\sqrt e)}$ and $-1$ above
\cite[(1.2) and Corollary~1]{ref4}. The same example occurs in work on
perfect powers \cite[p.~2]{ref5}, \cite[proof of Theorem~9 in the preprint]{ref6}.

When repetitions are allowed, equal length for a finite set is
equivalent by linear duality to the existence of a completely additive
$F\colon\mathbb N\to\mathbb Q$ equal to one on the set. Indeed, any
rational dependence among the prime-exponent vectors can be cleared
of denominators and split into two products. Equal length says exactly
that the coefficients of the dependence sum to zero. Thus assigning
one to each vector defines a linear functional on their span, which
extends to the whole space. The converse follows by applying $F$ to
the products. The same linear argument applies to an infinite
set, since each dependence involves only finitely many vectors.
For a fixed additive function, Erdős, Ruzsa and Sárközy
\cite[Theorem~2]{ERS} give a density bound of $1/2$ for a nonzero
level set. Their Theorem~6 also gives a finite bound $(1-c)N$ for
all sufficiently large $N$, with an absolute $c>0$ uniform over
the additive functions. As Tao noted
\cite{T}, the theorem of Granville and Soundararajan~\cite{ref4}
gives the sharp finite asymptotic $(\alpha+o(1))N$ with repetitions
(see also \cite[p.~1]{ref7}).

For subsets the duality argument breaks down. Li's example
$\{2,3,4\}$ has eight different subset products, yet $2\cdot2=4$.
Even a completely multiplicative sign cannot be negative throughout
this set, since its value at $4$ is positive. An exact sign does exist
under the stronger condition that no odd subset has square product.
Tao~\cite[p.~2 and footnote~4 of the preprint]{ref5} explains this equivalence and
records the resulting sharp bound and stability, crediting Granville
for the latter observation.

For distinct factors, Gessel~\cite{Gessel} obtained the bound $7/8$
when natural density exists, as reported by Li~\cite[p.~2]{ref7}.
Li~\cite[Theorems~1 and~2]{ref7} proved a harmonic bound implying
upper logarithmic density at most $1/2$, and the finite bound
$M(N)<(1-e^{-5000})N$ for $N\ge\exp(200000)$. Tao~\cite{T} tentatively
conjectured the equal-length asymptotic of Theorem~\ref{th:main},
and Li~\cite[p.~2]{ref7} repeated the conjecture. The $1/e$ bound on the upper density of one infinite set,
reported in \cite[p.~114]{ref2} and treated in \cite{Reconstruction}
and in the upper-density note of Ibáñez Sánchez~\cite{IS},
concerns a single set across all intervals.

The version merged into my repository on 14 December 2026~\cite{First}
already proves Theorem~\ref{th:main} under the equal-parity hypothesis.
In a manuscript dated 21 December 2026, Ibáñez Sánchez~\cite[finite note, Theorems~2 and~7 and Corollary~3]{IS}
obtains the same limiting density and stability by forbidding a single
prescribed difference $m$ between the lengths of two equal products,
for $1\le m\le N^{1/2+o(1)}$. A supplement of the same
date~\cite[Theorem~1]{ISshort} extends the range to
$m\le N/(\log N)^{74}$. Equal parity rules out every odd
difference, so the case $m=1$ implies our upper bound and stability
statement.

\subsection{Outline}
Equal products are detected by integrating the corresponding
monomials in independent unit complex numbers, one for each prime.
The parity assumption makes every surviving term in an alternating
sum positive. Averaging over this torus gives a completely
multiplicative function $f$ with values on the unit circle, close
to $-1$ on almost all of $A$. If $A$ is large, many powers of $f$
have large means. Halász's theorem then shows that the primes at
which $f$ differs appreciably from one have bounded reciprocal sum.
This lets us round the prime values so that almost all products close
to $-1$ become exactly $-1$. Projecting to roots of unity of order a
power of two preserves $-1$ and allows us to descend by squaring.
At each intermediate level we raise the lower-order roots to a
power that sends $-1$ to $+1$ and randomize the higher-order
prime values. A bound for real signs with large positive mean
then bounds the reciprocal sum of the primes to be randomized at
the next level. Throughout the descent we test the same rounded
function, so the error estimates remain uniform in the number of levels.
The last step gives a real sign to which the sharp spectrum theorem applies directly. For stability the initial density has no fixed surplus.
A positive proportion of integers avoiding every exceptional prime
supplies the uniform gain needed during the descent.

\section{From subset products to multiplicative functions}\label{sec:torus}

\begin{lemma}\label{lem:torus}
For each $A\subseteq[N]$ satisfying equal parity there is a completely
multiplicative $f\colon\mathbb N\to\mathbb C$ of modulus one such that
\[
  \#\{m\in A:|1+f(m)|>(\log N)^{-6}\}=o(N)
\]
uniformly in $A$ as $N\to\infty$.
\end{lemma}
\begin{proof}
We first discard the members of $A$ having a prime divisor exceeding $Y=N/(\log N)^{30}$. The loss is $o(N)$ by $\sum_{Y<p\le N}N/p=o(N)$ from Mertens. Throughout, logs are natural unless a base is indicated, with $\log_2 N=\log N/\log 2$. Call the remainder $B$. For $b\in B$, let $v_b=(v_p(b))_{p\le Y}$ be its prime-exponent vector. The number of distinct subset sums of these vectors is at most
\[
D=\prod_{p\le Y}(1+v_p(N!)),\qquad \log D\ll N/(\log N)^{29},
\]
since $B$ has no repeated integer and every $v_p(N!)\le N$.

Let $(z_p)_{p\le Y}$ be independent Haar-uniform points of the unit circle, and write $z^{v_b}=\prod_p z_p^{v_p(b)}$. Orthogonality gives
\[
\int\prod_{b\in B}|1-z^{v_b}|^2\,dz
=\int\prod_{b\in B}|1+z^{v_b}|^2\,dz
\ge 4^{|B|}/D .
\]

Indeed, the second integral counts ordered pairs of subsets with equal product, which gives the lower bound by Cauchy–Schwarz. In the first integral the same pairs have coefficient $(-1)^{|S|+|T|}=1$ by the parity hypothesis. Consequently some choice of $z$ satisfies
\[
D^{-1}\le\prod_{b\in B}\left(1-\tfrac14|1+z^{v_b}|^2\right)
\le \exp\left(-\tfrac14\sum_{b\in B}|1+z^{v_b}|^2\right).
\]

Extending the chosen prime values completely multiplicatively, and assigning $1$ at the discarded primes, gives a unit-circle-valued $f$ satisfying
\[
|1+f(b)|\le (\log N)^{-6}
\]
for all but $o(N)$ members of $A$. There are at most $4(\log N)^{12}\log D\ll N/(\log N)^{17}$ exceptions in $B$.
\end{proof}

Thus it suffices to bound the number of integers where a completely
multiplicative function approaches $-1$ at this scale.

\begin{proposition}\label{prop:conc}
Uniformly over all completely multiplicative $f\colon\mathbb N\to\mathbb C$
of modulus one, including functions depending on $N$, we have
\begin{equation}\label{eq:conc}
C_N(f):=\#\{m\le N: |1+f(m)|\le(\log N)^{-6}\}
\le (\alpha+o(1))N.
\end{equation}
\end{proposition}

The small tolerance in \eqref{eq:conc} allows us to take many powers
of $f$. At the coarser scale $1/\log N$, even the function
$m^{i\pi/\log N}$ is close to $-1$ on a positive proportion of $[N]$.

\section{Bounded reciprocal mass of the active primes}
\label{sec:active}

Set $H=\lfloor(\log N)^4\rfloor$ and $J=\lfloor H/\log N\rfloor$.
For a completely multiplicative function $f$ of modulus one we call
a prime $p\le N$ \emph{active} if $|1-f(p)|\ge4/J$.

\begin{lemma}\label{lem:active}
Suppose $N\to\infty$ and $f=f_N$ satisfies
$C_N(f)\ge(\alpha-o(1))N$. Then for all sufficiently large $N$
in the sequence,
\begin{equation}\label{eq:mass}
 \sum_{p\ {\rm active}}\frac1p\le C,
\end{equation}
where $C\ge1$ depends only on the mean threshold $d/2$.
\end{lemma}
\begin{proof}
For $1\le j\le H$, on the set counted in \eqref{eq:conc} we have
$|f(m)^j-(-1)^j|\le j|1+f(m)|\le (\log N)^{-2}$.
Taking real parts after multiplication by $(-1)^j$ shows that
the mean of $f^j$ has absolute value at least $2\alpha-1-o(1)=d-o(1)$,
hence at least $d/2$ for all large $N$.

For circle-valued prime functions write
\[
\mathbb D(g,h)^2=\sum_{p\le N}\frac{1-\Re(g(p)\overline{h(p)})}{p}.
\]

This is the square of a weighted Euclidean distance. In particular $\mathbb D$ satisfies the triangle inequality and is invariant under multiplication by the same phase. Write $n^{it}$ for the function $m\mapsto m^{it}$.

The large-mean consequence of Halász's theorem supplies $t_j$ with
\begin{equation}\label{eq:twist}
|t_j|\ll 1,\qquad \mathbb D(f^j,n^{it_j})\ll 1
\end{equation}
uniformly in $j$. To see this, write $s=1+1/\log N$ and let $F_j$
be the Dirichlet series of $f^j$. Define $R_j$ by
\[
 e^{-R_j}\log N=\max_{|t|\le\log N}
 \left|\frac{F_j(s+it)}{s+it}\right|.
\]
The Halász bound of Granville, Harper and Soundararajan
\cite[Corollary~1.2]{ref8} gives
\[
 \frac1N\left|\sum_{m\le N}f(m)^j\right|
 \ll (1+R_j)e^{-R_j}+\frac{\log\log N}{\log N}.
\]
Their parameter $\kappa$ is one since the logarithmic-derivative
coefficients at $p^a$ have modulus $\log p$. The lower bound $d/2$
bounds $R_j$ above. At a maximizer $t_j$ the quotient therefore
has modulus $\gg\log N$. As $|F_j(s+it_j)|\le\zeta(s)\ll\log N$,
this bounds $|t_j|$. Taking logarithms of absolute values in the Euler
products for $\zeta(s)$ and $F_j(s+it_j)$ gives \eqref{eq:twist},
since prime powers of exponent at least two contribute $O(1)$ and
$p^{-s}\ge e^{-1}/p$ for $p\le N$.

For bounded real $u$, $\mathbb D(n^{iu},1)\ll1$ implies $|u|\ll1/\log N$. Indeed the corresponding sum with weights $p^{-s}$ over all primes is still bounded, since $\sum_{p>N}p^{-s}\ll1$ by partial summation and Chebyshev. Thus $|\zeta(s+iu)|\gg\log N$ by Euler products, forcing the assertion by the simple pole at one. Applying this observation and the triangle inequality to \eqref{eq:twist} gives
\[
|t_{a+b}-t_a-t_b|\ll1/\log N\qquad(a,b\ge1,\ a+b\le H).
\]

Take $q=\lfloor H/j\rfloor$ and iterate to obtain $q t_j=t_{qj}+O(q/\log N)$. It follows that $|t_j|\ll1/\log N$ for $1\le j\le J$, since then $q\gg\log N$. Hence $\mathbb D(f^j,1)\ll1$ for these $j$, using $\sum_{p\le N}(\log p)^2/p\ll(\log N)^2$.

For $|z|=1$ with $|1-z|\ge4/J$ the geometric sum satisfies
$|\sum_{j=1}^J z^j|\le J/2$. Thus each active prime contributes
at least $1/(2p)$ to the average of the squared distances. It follows
that
\[
 \frac12\sum_{p\ {\rm active}}\frac1p
 \le \frac1J\sum_{j=1}^J\mathbb D(f^j,1)^2\ll1,
\]
which gives \eqref{eq:mass}.
\end{proof}

Replace $f(p)$ by $1$ at inactive primes to get $f_0$. This changes any value up to $N$ by at most $4\log_2 N/J=o(1)$, by complete multiplicativity.

\section{Rounding the prime values}
Outside a set of arbitrarily small proportion, the number of active
prime factors is bounded in terms of that proportion. We now
replace their phases by finitely many values so that proximity to
$-1$ becomes equality, up to a prescribed loss. Write $\mathcal U_j$
for the group of $2^j$-th roots of unity.

\begin{lemma}\label{lem:round}
For a sequence as in Lemma~\ref{lem:active}, there is a subsequence
on which the following holds for each fixed $\eta>0$. There is an
integer $r\ge1$ such that for every sufficiently large $N$ in this
subsequence there is a completely multiplicative $g\colon\mathbb N\to
\mathcal U_r$ with $g(p)=1$ outside the active primes and
\[
 \#\{m\le N: |1+f(m)|\le(\log N)^{-6},\ g(m)\ne-1\}\le\eta N .
\]
\end{lemma}
\begin{proof}
Form the measures $\mu_N=\sum_{p\ {\rm active}}p^{-1}\delta_{f(p)}$ on the circle. Their masses are bounded by \eqref{eq:mass}, so along a subsequence they converge weakly to a finite measure $\mu$. The mean number of active prime factors of $m\le N$, counted with multiplicity, is at most $\sum_{p\ {\rm active}}1/(p-1)\ll1$. Choose a fixed $K$ so the fraction with more than $K$ such factors is less than $\eta/2$.

For $1\le j\le K$ let $\mathcal L_j$ be the closed set of $j$-tuples of phases whose product is $-1$. Restricted to $\mathcal L_j$, the measure $\mu^{\otimes j}$ is supported in the measure-theoretic sense on tuples of atoms of $\mu$. Fixing the other coordinates determines the remaining one uniquely, so the part with a nonatomic coordinate has measure zero by Fubini. Choose a finite set $P$ of atoms such that
\[
\sum_{j=1}^K\mu^{\otimes j}(\mathcal L_j\setminus P^j)<\eta/4 .
\]

Choose pairwise disjoint open neighbourhoods of the points of $P$, with union $U$, small enough that any tuple of at most $K$ points of $U$ whose product is sufficiently close to $-1$ has rounded product \emph{exactly} $-1$ when each point is replaced by its neighbourhood centre. This follows by separation of the finitely many possible centre products from $-1$ whenever they are unequal to it.

Let $\eta_N=(\log N)^{-6}+4\log_2 N/J\to0$. The fraction of integers having exactly $j$ active factors, product of their phases within $\eta_N$ of $-1$, and at least one such phase outside $U$, is at most
\[
\mu_N^{\otimes j}\{(z_1,\ldots,z_j)\notin U^j:\ |1+z_1\cdots z_j|\le\eta_N\}.
\]

Indeed, for each ordered prime tuple the fraction of integers divisible by its product is at most the product of the reciprocals, including for repeated primes.
For any fixed $\xi>0$, the same set of tuples with $\eta_N$ replaced by
$\xi$ is closed and eventually contains the displayed set. The limsup
of the displayed mass is therefore at most $\mu^{\otimes j}(\mathcal L_j\setminus U^j)$, by weak convergence of the product measures on the compact space followed by $\xi\downarrow0$. Summing over $j\le K$ loses less than $\eta/2$ for large $N$. Integers with no active factors have $f_0(m)=1$.

We replace each active prime value in $U$ by its centre, and all
other prime values by one. At most $\eta N/2$ integers have more
than $K$ active factors and fewer than $\eta N/2$ further integers
counted by $C_N(f)$ have a phase outside $U$ among their active
factors. On the remaining integers counted by $C_N(f)$ the product
is exactly $-1$ after rounding, since $|1+f_0(m)|\le\eta_N$.

The subgroup of the circle generated by $P$ and $-1$ is finitely
generated abelian. Its torsion subgroup is finite cyclic and contains
$-1$, the unique element of order two. Projecting along a free
complement onto the $2$-primary part of the torsion subgroup preserves
$-1$. The image is $\mathcal U_r$ for some $r\ge1$ independent of
$N$. Composing the rounded function with this homomorphism gives $g$.
\end{proof}

\section{A real large-mean bound}

Our descent will produce signs of large \emph{positive} mean.
For those signs we need an upper bound on the reciprocal sum
of the negative primes. We derive it from Granville and Soundararajan
(GS), using the numbering of their preprint~\cite{ref4}.

\begin{lemma}\label{lem:real}
For every $\Delta>0$ there is $N_0(\Delta)$ such that, if $N\ge N_0(\Delta)$
and $h\colon\mathbb N\to\{\pm1\}$ is completely multiplicative with
$N^{-1}\sum_{m\le N} h(m)\ge d+\Delta$, then
\[
\lambda:=\sum_{\substack{p\le N\\h(p)=-1}}\frac1p <1/3 .
\]
\end{lemma}
\begin{proof} Write $y=\exp((\log N)^{2/3})$, $u=\log N/\log y$ and split $\lambda=\lambda_0+\lambda_1$ at $y$, with the first piece for $p\le y$. The deduction of Corollary 1 after \cite[Theorem~5.1]{ref4} gives uniformly
\[
\frac1N\sum_{m\le N}h(m)=
\prod_{\substack{p\le y\\h(p)=-1}}\frac{p-1}{p+1}\cdot\sigma(u)+o(1).
\]

The Euler product is the GS factor $\Theta(h,y)$ for a real sign.
The function $\sigma$ solves their integral equation for the prime averages $\chi(t)=\vartheta(y^t)^{-1}\sum_{p\le y^t}h_1(p)\log p$, with $h_1(p)=1$ for $p\le y$ and $h_1(p)=h(p)$ otherwise, $\vartheta(v)=\sum_{p\le v}\log p$, and $\chi=1$ for $0\le t\le1$ (also where $\vartheta(y^t)=0$). Their solution satisfies $\sigma(u)=1$ on $[0,1]$ and $u\sigma(u)=\int_0^u\sigma(u-t)\chi(t)\,dt$. Put
\[
I=\int_0^u(1-\chi(t))\,\frac{dt}{t}=2\lambda_1+o(1).
\]

For the last equality, change variables to $v=y^t$ and interchange the sum and integral. A negative prime $y<p\le N$ contributes $2\log p\int_p^N dv/(v\log v\,\vartheta(v))$. By the prime number theorem with $\vartheta(v)=v+O(v/\log v)$ this equals $2/p+O(1/(p\log p)+\log p/(N\log N))$, with total error $o(1)$.

If $I\ge1$, the running integral reaches one at some point no later than $u$, so \cite[Theorem~5.1]{ref4} gives $|\sigma(u)|\le d$ (their $\delta_1=-d$), which is impossible here. For $0\le I\le1$, \cite[Proposition~3.6]{ref4} gives
\[
\sigma(u)\le 1-I+\tfrac12 I^2\le 2^{-I}.
\]

Indeed their second inclusion-exclusion integral is at most $I^2$ by dropping the simplex restriction, and $\log(1-I+I^2/2)$ is convex on $[0,1]$, so it lies below the chord. The Euler factor product is at most $\exp(-2\lambda_0)\le 2^{-2\lambda_0}$. Hence
\[
d+\Delta\le 2^{-2\lambda}+o(1).
\]

Since $d>2^{-2/3}$ this proves the lemma. For an elementary check on this strict comparison, $t+1\ge2\sqrt t$ gives $d\ge 2\log(1+\sqrt e)-9+6e^{1/4}>0.64>2^{-2/3}$. Indeed $e^{1/4}>1.284$ by the first five terms of its series. With $q=\sqrt e/(2+\sqrt e)>0.451$, one has $\log(1+\sqrt e)>2(q+q^3/3+q^5/5)>0.97$.
\end{proof}

\section{Descending through the roots of unity}
\label{sec:descent}

\begin{proof}[Proof of Proposition~\ref{prop:conc}]
Suppose \eqref{eq:conc} fails, so $C_N(f)\ge(\alpha+4\gamma)N$
on some sequence for a fixed $\gamma>0$. We apply Lemma~\ref{lem:round}
with $\eta=2\gamma$. The two losses, at most $\gamma N$ for excess
multiplicity and $\gamma N$ for phases outside the chosen neighbourhoods,
leave a function $g$ with
\begin{equation}\label{eq:surplus}
 \#\{m\le N:g(m)=-1\}\ge(\alpha+2\gamma)N
\end{equation}
along a subsequence. For this same $g$ throughout the descent define
\[
\mathcal B_j=\{p\le N:g(p)\notin\mathcal U_j\},\qquad
\lambda_j=\sum_{p\in\mathcal B_j}1/p,\qquad
Z_j(m)=\sum_{p\in\mathcal B_j}v_p(m).
\]

For $m$ uniform up to $N$ we have, for all $1\le j\le r$,
\begin{equation}\label{eq:single}
\Pr(Z_j=1)\ge\lambda_j-\lambda_j^2-\pi(N)/N,\qquad
\Pr(Z_j\ge2)\le\lambda_j^2.
\end{equation}

For the first inequality start with $\sum_{p\in\mathcal B_j}\lfloor N/p\rfloor/N$, and for each $p$ subtract the probabilities of $pq\mid m$ for all $q\in\mathcal B_j$, including $q=p$. The second is the union bound over the same products. Whenever $j\ge1$ and $Z_j=1$ the product $g(m)$ lies outside $\mathcal U_j$, so it cannot be $-1$.

We show $\lambda_j<1/3$ by downward induction from $\lambda_r=0$ to $j=1$. Suppose this holds at some $j\ge2$. Form a \emph{real} completely multiplicative sign $h$ by taking
\[
h(p)=g(p)^{2^{j-1}}\quad (p\le N,\ p\notin\mathcal B_j)
\]
and independent fair signs at the primes of $\mathcal B_j$. Set
$h(p)=1$ above $N$. Taking powers first makes every unrandomized
prime value real. We distinguish three cases.

\begin{itemize}
\item On $Z_j=0$, $g(m)=-1$ implies $h(m)=+1$.
\item On $Z_j=1$, $g(m)\ne-1$ and $h(m)=+1$ with probability $1/2$.
\item On $Z_j\ge2$ we use only the trivial lower bound zero.
\end{itemize}

Averaging over the random signs, the gain over $\Pr(g(m)=-1)$ is
at least $\frac12\Pr(Z_j=1)-\Pr(Z_j\ge2)$. By \eqref{eq:single}
some choice of signs therefore satisfies
\[
\Pr(h(m)=1)\ \ge\ \Pr(g(m)=-1)
+\tfrac12\lambda_j(1-3\lambda_j)-\pi(N)/(2N)
\ \ge\ \alpha+2\gamma-o(1).
\]

Its mean exceeds $d+\gamma$ for large $N$. Every prime of $\mathcal B_{j-1}\setminus\mathcal B_j$ has $g(p)$ of order exactly $2^j$, hence $h(p)=-1$, so Lemma~\ref{lem:real} gives $\lambda_{j-1}-\lambda_j<1/3$. Consequently $\lambda_{j-1}<2/3$. If it were at least $1/3$, \eqref{eq:single} would give
\[
\Pr(g(m)\ne-1)\ \ge\ \Pr(Z_{j-1}=1)\ \ge\ 2/9-o(1)>1-\alpha,
\]
contradicting \eqref{eq:surplus}. This proves the induction.

At $j=1$ the prime values outside $\mathcal B_1$ are already real.
We keep them and independently choose fair signs on $\mathcal B_1$.
This preserves $g(m)=-1$ when $Z_1=0$ and gives a fair sign when
$Z_1=1$. Allowing a loss of the whole class $Z_1\ge2$, we obtain
a real completely multiplicative sign $h$ with
\[
\Pr(h(m)=-1)\ge\Pr(g(m)=-1)+\tfrac12\lambda_1(1-3\lambda_1)-\pi(N)/(2N)\ge\alpha+2\gamma-o(1).
\]

This contradicts \cite[Corollary~1]{ref4}, which bounds that
fraction by $\alpha+o(1)$.
\end{proof}

\begin{remark}
For $g(p)=e^{i\pi/4}$ and $g(q)=i$, randomizing $g(p)$ alone would
leave $pq$ with value $\pm i$ even though $Z_2(pq)=1$. Squaring
$g(q)$ first gives the required fair sign. For $r=1$ the intermediate
induction is empty.
\end{remark}

\section{The extremal density}\label{sec:sharp}
\begin{proof}[Proof of the density assertions in Theorem~\ref{th:main}]
By Lemma~\ref{lem:torus} every equal-parity set satisfies
$|A|\le C_N(f)+o(N)$ for some $f$. Proposition~\ref{prop:conc}
therefore gives $M(N)\le M_2(N)\le(\alpha+o(1))N$.
This completes the proof of the upper bound.

The set $E_N$ consists of all integers up to $N$ having exactly one prime factor (counted with multiplicity) exceeding $N^{1/(1+\sqrt e)}$. Their specified prime-factor count is completely additive and equals one, so even equal products with repetitions must have equal lengths. There can be at most two such factors in an integer up to $N$, since $3/(1+\sqrt e)>1$. Hence the set is exactly the negative set of the completely multiplicative sign that is negative on these large primes and positive on all smaller ones. By \cite[(1.2) and Corollary~1]{ref4} its size is $(\alpha+o(1))N$. A possible endpoint prime changes the count by $o(N)$. This establishes the extremal asymptotic.
\end{proof}

\section{Uniform avoidance with bounded reciprocal mass}

In the stability argument the fixed surplus in \eqref{eq:surplus}
disappears. A positive proportion of integers on which all the prime
values equal one will supply an additional contribution at each
intermediate stage of the descent.

\begin{lemma}\label{lem:avoid}
For each fixed $C\ge1$ there is $\kappa(C)>0$ such that, for every sufficiently large $N$ and every set $\mathcal S$ of primes $\le N$ with $\sum_{p\in\mathcal S}1/p\le C$, at least $\kappa(C)N$ integers $m\le N$ avoid every prime in $\mathcal S$.
\end{lemma}
\begin{proof}
Write $\rho=e^{-2C}$. Choose an odd integer $J_0$ so that $\sum_{k>J_0} C^k/k!<\rho/8$, a fixed integer $R> \max(16,4J_0)$, and an integer $L>8C/\rho$. For one of $b=R^{-i}$, $0\le i<L$, the primes of $\mathcal S$ in $(N^{b/R},N^b]$ have reciprocal sum $<\rho/8$, since these bands are disjoint.

For any $N^{b/2}\le T\le N^b$, the fraction, with denominator $T$, of positive integers up to $T$ avoiding $\mathcal S$ is at least $\rho/2$. Indeed, first consider $\mathcal S_0=\mathcal S\cap[1,N^{b/R}]$. The odd Bonferroni truncation at order $J_0$ (including order $0$) bounds its avoidance fraction below by
\[
\prod_{p\in\mathcal S_0}(1-1/p)-\sum_{k>J_0}\frac{C^k}{k!}
-O_{J_0}\left(N^{bJ_0/R}/T\right) .
\]

The last term accounts for all floors, including order zero. The product is at least $\rho$, since $\log(1-1/p)\ge-2/p$. The error is $o(1)$ uniformly, as $J_0/R<1/4$ and $b$ belongs to a fixed finite set. Primes of $\mathcal S$ in $(N^{b/R},N^b]$ cost at most $\rho/8$ by the union bound, and no larger ones can divide an integer up to $T$.

We now multiply integers $m$ avoiding $\mathcal S$ by products $D_0$
of primes outside $\mathcal S$, chosen so that the upper limit
$N/D_0$ for $m$ lies in $[N^{b/2},N^b]$. Consider the primes
$p\notin\mathcal S$ with $\log p/\log N\in (b/8,b/4]$. Their
reciprocal sum is at least $\log 2-\rho/8-o(1)>1/2$ by Mertens's
theorem and the band bound. We divide this exponent interval into
$\lceil13/b\rceil\le14/b$ equal half-open intervals, each of length
at most $b^2/100$. For at least one such interval $(t,t+w]$ the
corresponding primes outside $\mathcal S$ have reciprocal sum at
least $b/28$. Write $\mathcal P$ for these primes and set
\[
k=\left\lceil\frac{1-7b/8}{t}\right\rceil,\qquad 1\le k\le 8/b .
\]

For each ordered $k$-tuple of $\mathcal P$, allowing repetitions, put $D_0=p_1\cdots p_k$. Since $1-7b/8\le kt\le1-5b/8$ and $kw\le 0.08b$, one has $N^{b/2}\le N/D_0\le N^b$. At least $\rho N/(2D_0)$ integers $m\le N/D_0$ avoid $\mathcal S$, and then so does $D_0m$. Summing gives at least
\[
\frac{\rho N}{2}\left(\frac b{28}\right)^k
\]
such representations. Each $n\le N$ has at most $8/b$ prime factors $>N^{b/8}$ counted with multiplicity, so it has at most $(8/b)^k$ of these representations, since the tuple determines $m$. The minimum of $\frac\rho2(b^2/224)^k$ over the stated finite ranges of $b,k$ gives a positive $\kappa(C)$ independent of all later rounding choices.
\end{proof}

\section{Stability}
\begin{proof}[Proof of stability in Theorem~\ref{th:main}]

Suppose there is a sequence $N\to\infty$ of sets $A\subseteq[N]$ satisfying equal parity with $|A|\ge(\alpha-o(1))N$ and $|A\triangle E_N|>\varepsilon N$ for some fixed $\varepsilon>0$.

By Lemma~\ref{lem:torus} a completely multiplicative $f=f_N$
satisfies $|1+f(m)|\le(\log N)^{-6}$ on all but $o(N)$ members of $A$.
Thus $C_N(f)\ge(\alpha-o(1))N$, and Lemma~\ref{lem:active}
bounds the reciprocal mass of the active primes by a constant $C\ge1$
depending only on the threshold $d/2$.

On the subsequence of Lemma~\ref{lem:round} we successively take
$\eta=1/\ell$ and choose one sufficiently large index for each $\ell$,
in increasing order. Then $g(m)=-1$ on all but $o(N)$ members of $A$.
The order $2^r$ can now vary with $N$, but the primes with $g(p)\ne1$
are still active. Lemma~\ref{lem:avoid} therefore gives the second
bound below for $m$ uniform up to $N$.
\[
\Pr(g(m)=-1)\ge\alpha-o(1),\qquad
\Pr(\text{all prime factors of }m\text{ have value }1)\ge\kappa(C).
\]

With $\mathcal B_j,\lambda_j,Z_j$ as in Section~\ref{sec:descent},
we repeat the descent using \eqref{eq:single}. For $j\ge2$ with
$\lambda_j<1/3$, some choice of signs now gives
\[
\Pr(h(m)=1)\ge
\Pr(g(m)=-1)+\kappa(C)
+\tfrac12\lambda_j(1-3\lambda_j)-\frac{\pi(N)}{2N}.
\]

The additional term consists of integers avoiding the primes with $g(p)\ne1$. They lie in $Z_j=0$, have $g(m)=+1$, and contribute to $h(m)=+1$ for every choice. Thus the real mean exceeds $d+\kappa(C)$ eventually. Lemma~\ref{lem:real} still gives $\lambda_{j-1}-\lambda_j<1/3$. As before, \eqref{eq:single} rules out $\lambda_{j-1}\in[1/3,2/3]$, since $2/9>1-\alpha$. Descending from $\lambda_r=0$ gives $\lambda_1<1/3$. No errors accumulate with $r$. Every estimate concerns the original $g$, and the threshold for $N$ is independent of $j,r$.

In fact $\lambda_1<1/4$ eventually, since otherwise \eqref{eq:single} gives $\Pr(g(m)\ne-1)\ge3/16-o(1)>1-\alpha$. At $j=1$ the final randomization in Section~\ref{sec:descent} therefore supplies a real completely multiplicative sign $h$ with
\[
\Pr(h(m)=-1)\ge \Pr(g(m)=-1)+\lambda_1/8-\pi(N)/(2N).
\]

By \cite[Corollary~1]{ref4}, the left side is at most $\alpha+o(1)$. Hence $\lambda_1=o(1)$ and the mean of $h$ is $-d+o(1)$. The sign $h$ agrees with $g$ on all but $o(N)$ integers up to $N$, by the union bound for $\mathcal B_1$.

The equality characterization of the same corollary gives
\[
\sum_{\substack{p\le N\\h(p)\ne h_*(p)}}\frac1p=o(1),
\qquad h_*(p)=
\begin{cases}
1,&p\le N^{1/(1+\sqrt e)},\\
-1,&p>N^{1/(1+\sqrt e)} .
\end{cases}
\]

An endpoint prime contributes $o(1)$. The union bound again implies that $h$ and the completely multiplicative extension of $h_*$ agree on all but $o(N)$ integers. Its negative set is exactly $E_N$ by Section~\ref{sec:sharp}. Therefore $|A\setminus E_N|=o(N)$, and $|E_N|=(\alpha+o(1))N$ with $|A|\ge(\alpha-o(1))N$ gives $|A\triangle E_N|=o(N)$. This contradicts the choice of sequence and proves stability.
\end{proof}

%% file: references.tex
\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
The Lean theorem \texttt{erdos786} proves the two density limits,
the properties of the comparison set and the uniform stability
statement. The formal proof bounds the reciprocal mass of the active primes
without Halász's theorem and derives the real-sign estimates directly,
whereas the written proof uses \cite[Corollary~1.2]{ref8} and the spectrum theorem of Granville
and Soundararajan.
The \href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/R199-LEAN-SCOPE.md}{formalization notes}
in the \href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/number-theory-and-additive/r199-erdos-786-finite-product-density/PROOF.md}{repository copy}~\cite{Archive}
give the precise scope and sources of the Lean proof.

To accommodate Hexagon's file-count limit, the sources of the
101 project modules are stored
as JSON data in \path{anc/formalization/sources.json}. Running
\texttt{python3 anc/replay.py} from the extracted ZIP's root directory
automatically reconstructs the original source files, verifies their
SHA-256 checksums and replays the proofs.

The file \path{anc/chronology.json} contains the earlier text
and the GitHub record of the merge of 14~December 2026
(commit \texttt{ed0940da8a}).

\Needspace{18\baselineskip}
\provenance
This paper adapts the proof in my archive~\cite{Archive}, whose mathematical
texts are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

I asked small swarms of AI agents to identify open problems in
mathematics and try to solve them. OpenAI's GPT-6.3 and GPT-6.2 Astra
agents did most of the work on the proofs, formalized the results in
Lean and drafted and revised the manuscript. I credit the agents with
all the key new ideas. Anthropic's Claude Fable 5.2
reviewed the arguments and the exposition.

I am an MSc student in mathematics and am not affiliated with any
research group. This topic is outside my area of expertise, and I do
not understand most of the arguments in this paper. Nevertheless, I
had independent agents check the arguments line by line and later
had them formalize the theorems in Lean, so I believe that what I present is correct.

Other models helped maintain the repository. \par\smallskip
An earlier draft of this paper appeared in version~4.0.0 of the archive on 31 December 2026 (\doiref{10.5281/zenodo.25844374}).

\funding
I received no external funding for this work and have no competing
interests to declare.\par